\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\1}{\mathbf 1}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Joint event probabilities on Markov trees]{Finite-state reduction for joint event probabilities on Markov trees under maximal correlation bounds}
\subjclass[2020]{Primary 60J05, 60E15; Secondary 90C22, 62H20}
\keywords{Maximal correlation, Markov tree, hitting probability, occupancy of a rectangle, latent variable, semidefinite programming}
\hypersetup{pdftitle={Finite-state reduction for joint event probabilities on Markov trees under maximal correlation bounds},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
Consider the largest probability of simultaneous local events on a Markov tree with prescribed event probabilities and edge bounds on maximal correlation. Replacing each internal state space by $k+1$ states costs at most $1/k^2$ per internal vertex, independently of degree. A geometric partition gives relative accuracy even for rare events. For three observations the optimum is a semidefinite program with a three-state middle variable. For any number of identical branches in a star the optimum reduces to a concave maximization in one variable and again needs only three central states. For arbitrary heterogeneous stars with $d$ leaves an optimizer uses at most $d+1$ central states. A rational flow program gives a fully polynomial relative approximation scheme including rare events.
\end{abstract}
\maketitle

\section{Confinement under local information}

Let $T$ be a finite tree. A Markov law on $T$ is obtained by sampling a root and then sampling each child from a kernel given its parent, with independent branches conditional on the parent. State spaces may be arbitrary standard Borel spaces. The law factors in this way for every choice of root, by reversing kernels on the path to the new root. Prescribe numbers
\[
 \PP(X_v\in A_v)=p_v,\qquad \rho(X_v,X_u)\le r_{vu}\quad(vu\in E(T)).
\]
Here $\rho$ is the supremum of the correlation between square-integrable real functions of the two states with positive variances \cite[Eq.~(10)]{Renyi}, taken as zero if a state is constant. Let $M$ be the supremum of $\PP(\forall v,\ X_v\in A_v)$ over all such laws, state spaces and events. Thus the edge bounds control the full hidden states, not just the observed bits.

For paths this question concerns survival against moving targets. Expander confinement estimates such as \cite[Proposition 4.1]{TZ} give explicit upper bounds for a common walk operator. We optimize over the kernels as well. The resulting problem also includes conditionally independent measurements of a hidden population and trees of linked latent variables.

Let $J$ be the vertices of degree at least two. Write $M_k$ for the supremum with at most $k+1$ states per internal vertex, of which at most $k$ belong to its event and at most one lies outside. Leaves are binary.

\begin{theorem}\label{finite}
For every integer $k\ge1$,
\[
 0\le M-M_k\le k^{-2}\sum_{v\in J}p_v .
\]
If $m=\prod_v p_v>0$, $l=|J|\ge1$ and $0<\epsilon<1$, then
\[
 M_k\ge (1-\epsilon)M\quad\text{for}\quad
 k=1+\left\lceil\sqrt{2l/\epsilon}\,
                 \log\frac{2l}{\epsilon m}\right\rceil .
\]
Each finite supremum is attained. For rational data it is the optimum of an explicit compact semialgebraic problem.
\end{theorem}

\section{Compressing one state}

\begin{lemma}\label{mean}
Let $f_1,\ldots,f_d$ be random variables in $[0,1]$ on a common probability space. If $L\le W=\prod_j f_j\le U$, then
\[
 \E W-\prod_j \E f_j\le(\sqrt U-\sqrt L)^2 .
\]
The coefficient one cannot be decreased uniformly in $d$ and $L,U$.
\end{lemma}
\begin{proof}
If $L>0$, Jensen's inequality gives
$\prod_j \E f_j\ge\exp(\E\log W)\ge1/\E(1/W)$. Since
$W+LU/W\le L+U$, the result follows from the arithmetic-geometric mean inequality. When $L=0$ use $\E W\le U$. For sharpness set all the $f_j$ equal to a common indicator with probability $1-1/\sqrt d$ and let $d\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
At a vertex $v$, root the tree there. Write $f_j(X_v)$ for the conditional probability of success throughout its $j$th branch. The objective is $\E[\1_{A_v}W(X_v)]$ with $W=\prod_j f_j$. Merge all off-event states. Partition the event by the $k$ consecutive intervals of width $1/k$ for $\sqrt W$, assigning boundary points once. In each new state independently resample the branches from their conditional laws given this state. Equivalently, use the conditional law of the neighboring variable given the new state and retain the original subtree kernels. This keeps every vertex marginal away from $v$ and every nonincident edge law. On incident edges the first variable has been coarsened, which cannot increase maximal correlation. Inside an event cell the new success probability is the product of the conditional means. Lemma~\ref{mean} bounds the loss by $1/k^2$ there, hence by $p_v/k^2$ in total. At leaves retaining the event alone costs nothing since there is only one branch. Apply the replacements successively to the current tree. No earlier alphabet grows.

For relative accuracy use one cell $W<\alpha=\epsilon m/(2l)$ on the event, and divide $[\alpha,1]$ into intervals with upper-to-lower ratio at most $e^\delta$, $\delta=\sqrt{\epsilon/(2l)}$. The loss on a large cell with lower endpoint $L$ is at most
$L(e^{\delta/2}-1)^2\le\delta^2 L$, and on the small cell at most $\alpha$. Since every intermediate objective is at most $M$, the sum of all losses is at most $l(\delta^2M+\alpha)\le\epsilon M$ by the independent construction $M\ge m$.

Finally use a root probability vector and row-stochastic transition matrices as variables. Vertex and edge masses are polynomial in their entries. For adjacent marginal vectors $a,b$ and joint matrix $C$ the bound on correlation is equivalent to
\[
 \begin{pmatrix}
 r(\operatorname{diag}a-aa^t)&C-ab^t\\
 C^t-ba^t&r(\operatorname{diag}b-bb^t)
 \end{pmatrix}\succeq0.
\]
Indeed test the quadratic form on arbitrary functions with arbitrary relative scaling and sign. This also handles zero-mass states. All constraints are closed on a compact product of simplices and the objective is polynomial. Use principal minors to obtain polynomial constraints.
\end{proof}

The relative guarantee bounds the number of states. Global solution of the resulting polynomial optimization can be expensive. We next give two cases in which the hidden alphabet can be eliminated completely.

\section{A three-observation formula}

Suppose a central event $A$ has probability $0<s<1$. Two leaves have probabilities $p_i\in(0,1)$ and maximal correlation bounds $r_i$. Put $v_i=r_i^2p_i(1-p_i)$. For each leaf define
\begin{align*}
 I_i&=\{x\in[0,1]:0\le p_i-sx\le1-s,\quad
                   s(x-p_i)^2\le(1-s)v_i\},\\
 B_i(x)&=\big(p_i^2+v_i-(p_i-sx)^2/(1-s)\big)/s,\\
 V_i(x)&=\min\{x,B_i(x)\}-x^2 .
\end{align*}
For the conditional success probability $f_i(X)$ given the center $X$, the necessary and sufficient constraint on a binary leaf is
\[
 \E f_i=p_i,\quad 0\le f_i\le1,\quad \Var f_i\le v_i .
\]
Indeed the centered functions of a Bernoulli variable are one-dimensional, and maximizing over central functions gives the norm of the conditional expectation. For general leaves this constraint is necessary, and any such list of functions can be realized by independent Bernoulli draws given $X$. Consequently $I_i$ is precisely the feasible range of $x=\E[f_i\mid A]$ and $V_i(x)$ the largest feasible conditional variance there. Take $f_i$ constant off $A$ to leave the most variance for $A$.

\begin{theorem}\label{three}
For the three-vertex path,
\[
 M=s\max_{x\in I_1,\,y\in I_2}
 \min\{x,y,xy+\sqrt{V_1(x)V_2(y)}\}.
\]
The center needs at most two on-event states and one off-event state. Equivalently maximize $sz$ subject to $x\in I_1,y\in I_2$, $z\le x,y$, and
\[
 \begin{pmatrix}1&x&y\\x&a&z\\y&z&b\end{pmatrix}\succeq0,\qquad
 a\le x,\ a\le B_1(x),\quad b\le y,\ b\le B_2(y).
\]
The quadratic hypographs admit two-by-two semidefinite representations.
\end{theorem}

\begin{proof}
The upper bounds on the product follow from $f_i\le1$ and Cauchy--Schwarz \cite[cf.~Theorem~2]{HS}. Fix $x,y$ and let
$c=\min\{x(1-y),y(1-x),\sqrt{V_1(x)V_2(y)}\}$. For $c=0$ constants suffice. Otherwise choose positive $\sigma,\tau$ with product $c$ and squared values bounded by $V_1(x),V_2(y)$ respectively. The intervals
\[
 [\sigma/(1-x),x/\sigma],\qquad
 [\tau/(1-y),y/\tau]
\]
intersect by the two cross bounds on $c$ and the individual variance bounds. For any $u$ in the intersection let $Z$ have values $-u,1/u$ and mean zero, hence variance one. On $A$ set $f_1=x+\sigma Z$, $f_2=y+\tau Z$. These are in $[0,1]$, and the conditional product mean is $xy+c$. Use the specified constants outside $A$. The matrix condition is necessary by taking second moments on $A$, and by the Schur complement gives the same upper bound. For instance $a\le B_1(x)$ is equivalent to positivity of the two-by-two matrix with diagonal $p_1^2+v_1-sa,1-s$ and off-diagonal $p_1-sx$.
\end{proof}

\section{Many measurements of one hidden state}

Let a star have $d\ge2$ leaves with common success probability $p$ and common bound $r$. Use $I,B,V$ from the preceding section with these data.

\begin{theorem}\label{star}
Set $a(x)=x-V(x)/(1-x)$ for $x<1$ in $I$. Then
\[
 M=s\max_{x\in I}\left\{1-(1-x)\sum_{j=0}^{d-1}a(x)^j\right\},
\]
where the objective inside braces at $x=1$ is one. The maximand is concave. The same three central states suffice for every $d$.
\end{theorem}

\begin{proof}
H\"older on $A$ bounds the conditional mean of the product by the largest feasible conditional $d$th moment for one leaf. Identical conditional probabilities attain this bound. For fixed $x<1$, take the two points $a(x),1$ with mean $x$ and variance $V(x)$. To see optimality, interpolate $t^d$ by a quadratic matching value and derivative at $a(x)$ and value at one. The interpolation remainder has sign $(t-a(x))^2(t-1)$ since the third derivative is nonnegative on $[0,1]$. The quadratic coefficient is nonnegative by convexity. Its expectation thus bounds the desired moment using the variance cap, with equality for the two points. The resulting expression is the displayed sum. At $x=1$ use a constant. Mixing two feasible central experiments with fixed $s,p$ preserves feasibility of the variance budget and interpolates the conditional means and moments. This proves concavity.
\end{proof}

For $s=p=1/2$, $r=1/5$, a binary center has success probability at most $(3/5)^d/2$. In contrast, let the success probability given the center be one on mass $1/26$ and $12/25$ elsewhere, with the first mass entirely inside $A$. Its mean is $1/2$ and variance $1/100$. The joint probability is at least $1/26$ for every $d$. Edge correlation control therefore permits an exponential loss from restricting the hidden state to an event bit.

The companion evaluates the homogeneous formula by interval search, and gives rigorous grid error formulas for the two-leaf problem. On $I_i$, $|V_i'|\le2$ wherever differentiable, since $B_i'=2(p_i-sx)/(1-s)\in[0,2]$. If both coordinates move by at most $h$, the product of conditional standard deviations changes by at most $\sqrt{2h}$ by $V_i\le1/4$. Thus the best grid value multiplied by $s$ is within $s(2h+\sqrt{2h})$ of $M$ whenever every point of each interval lies within $h$ of a grid node.

\section{Heterogeneous stars}

Let the $d\ge2$ leaves have arbitrary probabilities $p_i$ and edge bounds $r_i$. As in Section 3, put $v_i=r_i^2p_i(1-p_i)$ and let $s$ be the central event probability. The state of the center can be taken to be a bit $a$ and a vector $x\in[0,1]^d$, with
\[
 \E a=s,\quad \E x_i=p_i,\quad \E(x_i-p_i)^2\le v_i.
\]
The leaves are independent given this state, with conditional probabilities $x_i$. We maximize $\E[a\prod_i x_i]$. This includes the case $s=1$ of an unobserved center.

\begin{theorem}\label{hetero}
The maximum is attained by at most $d$ states on the central event and one outside it. The on-event vectors form a coordinatewise increasing chain. For consecutive vectors the higher one has at least one newly saturated coordinate, equal to one.
\end{theorem}

\begin{proof}
Choose among the optimizers of the product one maximizing
$\E[a(\sum_i x_i^3+\sum_{i<j}x_ix_j)]$. There is a finitely supported choice by compactness of the convex hull of the continuous moment and two objective vectors and Carath\'eodory's theorem. Off the event collapse all states to their mean by Jensen's inequality.

Two incomparable on-event vectors cannot coexist. Move equal positive masses from them to their coordinatewise minimum and maximum. This preserves all coordinate marginals, improves the sum of pair products strictly, and does not decrease the product. The last assertion follows by factoring out unchanged coordinates and multiplying the nonnegative product differences on the two moving sets. This is the comonotone rearrangement principle discussed in \cite{PW}.

Consider two distinct ordered on-event atoms $x\le y$. Suppose $y$ has no newly saturated coordinate. The line $x+t(y-x)$ then stays in the cube up to some $t_+>1$. Along it both objectives have nonnegative third derivative since all coordinates and increments are nonnegative. For the tie-breaking objective the derivative is strictly positive. Conditional on the two atoms, let $m\in(0,1)$ be the mass at $t=1$. Replace the law on $\{0,1\}$ by one on
\[
 t_-=m-\frac{m(1-m)}{t_+-m},\qquad t_+
\]
with the same mean $m$. Since $0<t_-<m$, this preserves the variance $m(1-m)$, hence every first and second coordinate moment. For each objective $g$ a quadratic matching $g,g'$ at $t_-$ and $g$ at $t_+$ majorizes $g$ at zero and one, by the interpolation remainder. For the second objective the majorization is strict. This contradicts the choice and proves progressive saturation.

There are at most $d+1$ on-event states. If there are $d+1$, the last pair has respectively $d-1$ and $d$ saturated coordinates. They differ in just one coordinate. Merge them at their weighted mean, preserving the first objective since the product is affine on this segment. This can only reduce the second moments. The merged state retains all $d-1$ earlier saturations and the chain has length $d$.
\end{proof}

\begin{theorem}\label{relative-star}
For rational inputs and $0<\epsilon<1$ a feasible experiment of value at least $(1-\epsilon)M$ can be constructed in time polynomial in the input bit length and $1/\epsilon$.
\end{theorem}
\begin{proof}
Assume $s\prod_i p_i>0$, since otherwise the independent law suffices. Set $\eta=\epsilon/(4d)$. For $v_i>0$ take a rational $u_i$ with $\sqrt{v_i}/2\le u_i\le\sqrt{v_i}$, for example a power of two. Make a grid from $p_i$ in both directions, taking a step of size $\eta(u_i+|x-p_i|)$ at point $x$ and stopping at the relevant endpoint. Its length is $O(1+\eta^{-1}\log(1+1/u_i))$. Use the singleton $p_i$ for $v_i=0$.

Shrink each conditional probability by replacing it with $y_i=(1-\eta)x_i+\eta p_i$, then round independently to neighboring grid points with conditional mean $y_i$. The extra unconditional variance is at most
$\eta^2\E(u_i+|y_i-p_i|)^2/4\le\eta^2 v_i$ by the interval variance bound. Thus the final variance is at most $[(1-\eta)^2+\eta^2]v_i\le v_i$, while the product objective retains a factor at least $(1-\eta)^d$.

To optimize on the grid, make a layered graph starting with a choice of $a$ and a running product initialized to one. At step $i$ choose one grid value and update the product, rounding down to a power of $1-\eta$. Keep powers through the first at most
$\tau=\epsilon\prod_i p_i/4$. Send smaller values to zero. The final rounded product $z$ satisfies
\[
 (1-\eta)^d\prod_i x_i-\tau\le z\le\prod_i x_i
\]
for any path of grid values $x_i$, by induction until underflow and monotonicity thereafter. Maximize the terminal reward $az$ over unit flows with the required bit frequency and the $2d$ moment constraints on the arcs. Every distribution of grid vectors yields such a flow, and every flow decomposes into paths defining feasible central states. The returned experiment therefore has true value at least
$(1-\eta)^{2d}M-s\tau\ge(1-\epsilon)M$
using $M\ge s\prod_i p_i$.

The graph has $O(1+\eta^{-1}\log(1/\tau))$ product states per layer. The step counts, rational bit lengths, comparisons and linear program size are polynomial in the indicated parameters, including when the optimum is exponentially small. A path decomposition uses no more paths than arcs. The companion constructs the coordinate grids and product states as rational numbers.
\end{proof}

\end{document}